\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{RGB}{26,64,103}
\definecolor{rust}{RGB}{153,56,19}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{pdftitle={A seven-dimensional counterexample to the Singer conjecture},
 pdfauthor={Xuyang Peng}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F_2}
\newcommand{\C}{\mathbb C}
\newcommand{\bb}[1]{b_{#1}^{(2)}}
\newcommand{\LL}{\ell^2}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\cd}{\operatorname{cd}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\aug}{\operatorname{aug}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{A seven-dimensional counterexample\\to the Singer conjecture}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
We construct a closed connected orientable aspherical PL $7$-manifold
whose ordinary $\LL$-Betti numbers are positive in degrees three and four
and vanish in every other degree. Their common positive value can be
made arbitrarily large.

The construction starts with a one-sided inverse in a group algebra
over $\F$, due to OpenAI. We turn its defect into an integral matrix
which has a left inverse modulo two and a nonzero kernel on complex
$\LL$. A square complex built from matchings keeps the dimension
of the auxiliary classifying space down to two. A graph product over a regular cover then
gives a finite four-dimensional classifying space with positive fourth
$\LL$-Betti number and cohomological dimension at most three over $\F$.
We prove that the latter condition permits a smooth seven-dimensional
thickening. An explicit integral formula turns the splitting modulo
two into a correction of the attaching spheres by belt spheres.
Finally, vanishing for the
links in a barycentric subdivision keeps the fourth $\LL$-Betti number
positive when we close the manifold by reflection.
\end{abstract}

\tableofcontents

\section{Introduction}

The Singer conjecture predicts that the square-summable homology of the
universal cover of a closed aspherical manifold is concentrated in the
middle dimension \cite[Conjecture~0.3]{DO}. In odd dimensions it predicts vanishing in every
degree. We give a counterexample.

\begin{mainthm}\label{thm:main}
For every $C>0$ there is a closed connected orientable aspherical
PL manifold $M$ of dimension seven with
\[
  \bb3(M)=\bb4(M)>C,\qquad
  \bb i(M)=0\quad(i\notin\{3,4\}).
\]
\end{mainthm}

Here $\bb i(M)=\bb i(\widetilde M;\pi_1M)$ uses reduced homology with
the ordinary complex regular representation. Recall that a closed
orientable surface $\Sigma_2$ of genus two has $\bb0=\bb2=0$
by infinitude of its group and duality, and $\bb1=2$ by the Euler
characteristic formula. Thus the $\LL$ K\"unneth formula gives
\[
           \bb{4a+b}(M^a\times \Sigma_2^b)=\bb4(M)^a\,2^b
                        \qquad(a\ge1,\ b\ge0).
\]
The excess of this degree over half the dimension is $a/2$.
In particular there are counterexamples in every odd dimension
at least seven and every even dimension at least fourteen.

\subsection{Why dimension seven?}

Consider a group $G$ with a finite four-dimensional classifying space
and $\bb4(G)>0$. Handles in general position give a compact
eight-dimensional manifold with boundary of this homotopy type
\cite[Introduction, p.~2]{ADOS}. In dimension eight, degree four is exactly the
degree allowed by Singer. To put it above the middle we must save a
dimension. The first difficulty occurs when attaching the $4$-handles.
Their attaching spheres have dimension three in a boundary of dimension
six, so they meet in points.

There is a useful precedent for saving this dimension. Avramidi,
Okun and Schreve \cite[Theorem~6.1]{AOSgrowth} start from a
three-dimensional flag complex $L$. If $H_3(L;\F)=0$, a graph product
of finite groups over $L$ has a finite-index subgroup admitting a compact
aspherical seven-dimensional manifold model. Large vertex groups allow
one to transfer homology of $L$ into degree four of the graph product
\cite[Theorem~5.1 and Corollary~5.2]{AOSgrowth}. The difficulty for
ordinary $\LL$-homology is already visible in the top boundary of $L$.
If it is injective modulo two, a maximal minor is odd, so it is injective
over $\C$ as well.

We replace $L$ in this comparison by an infinite regular cover $Y$ of a
finite complex, with deck group $\Gamma$. The two conditions we arrange are
\begin{equation}\label{eq:pair}
         H_c^3(Y;\F)=0,\qquad \bb3(Y;\Gamma)>0 .
\end{equation}
The first is a splitting over $\F[\Gamma]$. The second detects a
kernel after completion over $\C$. A group ring in which a one-sided
inverse fails to be two-sided makes room for both conditions.
The distinction survives passage to a finite classifying space.

\begin{mainthm}\label{thm:group}
For every $k\ge3$ and every $C>0$ there is a group $G$ with a finite
$k$-dimensional classifying space such that
\[
            \cd_{\F}G\le k-1,\qquad \bb k(G)>C .
\]
\end{mainthm}

Theorem~\ref{thm:group} is impossible for residually finite groups.
Indeed, the bound on cohomological dimension passes to finite-index
subgroups by restricting a projective resolution. Every finite cover
of the classifying space therefore has zero $k$th homology over
$\F$, hence also over $\C$ by the same minor argument. For a
residually finite group, L\"uck approximation
\cite[Theorem~13.3(1)]{Luck} along a nested sequence of finite-index
normal subgroups with trivial intersection would give $\bb k(G)=0$.

The following thickening result needs only the cohomological
condition in its topological form. A thickening here means a manifold of the indicated
homotopy type.

\begin{mainthm}\label{thm:thick}
Let $d=3$ or let $d\ge4$ be even. Let $K$ be a finite connected
$(d+1)$-dimensional CW complex whose fundamental group has no elements
of order two. If
\[
                      H_c^{d+1}(\widetilde K;\F)=0 ,
\]
then $K$ is homotopy equivalent to a compact connected orientable
smooth $(2d+1)$-manifold with nonempty boundary.
\end{mainthm}

Taking $k=4$ and $d=3$ gives a compact aspherical $7$-manifold $N$
with $\bb4(N)>C$. Its group acts freely and cocompactly on $\widetilde N$
and freely and properly on the contractible interior. This also
disproves the cocompact action dimension conjecture of Okun and Schreve
\cite[\S4]{OS} and the action dimension conjecture of Davis and Okun \cite[Conjecture~0.8]{DO}
as formulated in \cite[\S7]{ADOS}. The latter predicts that
$\bb k(G)>0$ forces every contractible manifold admitting a proper
$G$-action to have dimension at least $2k$. For comparison, the product of four free
groups of rank two has $\bb4=1$ by K\"unneth and has action
dimension exactly eight by the obstructor calculation of Bestvina,
Kapovich and Kleiner \cite{BKK}.

\subsection{The proof}

\paragraph{A matrix with two different ranks.}
We start from a theorem of OpenAI \cite[Theorem~1.1]{OAI}.
There is a group $H$ with a finite two-dimensional classifying
space and $a,b\in\F[H]$ with $ab=1\ne ba$. We use both the one-sided
inverse and the dimension bound. Mghirbi and Douglas
\cite[Main Theorem]{MD} use the same construction in characteristic
two and extend the result to every prime.

In Section~\ref{sec:matrix} we use the idempotent $c=1-ba$ twice.
First we arrange that the ideal it generates contains a difference
$z-1$ with $z$ of infinite order. Each summand of $c$ prescribes a
matching, and each matched pair gives a square. Omitting just one
square leaves the desired difference and makes its nontriviality
visible in a vertex link. Amalgamating with Higman's group along
$\langle z\rangle$ puts a whole augmentation ideal in $(c)$.
Second, the identities $ac=cb=0$ allow us to complete a matrix of
relations to a square matrix with a left inverse modulo two.
An integral relation among the rows survives the completion and forces
a positive von Neumann nullity.

\paragraph{Keeping both properties on a classifying space.}
In Section~\ref{sec:group} we realize the matrix on a regular cover
and take a graph product over the vertices upstairs. Its chamber
stabilizers record the deck group. After replacing the chamber tips
by free contractible spaces, the top differential has two parts.
One repeats the old differential separately in every chamber and
already splits modulo two. The other identifies faces shared by
$q$ chambers. The extra equations cost at most a constant times
$1/q$ in normalized von Neumann dimension.

\paragraph{Disjoining the attaching spheres.}
Section~\ref{sec:thicken} proves Theorem~\ref{thm:thick}. In dimension
seven, write $P$ for the top cellular boundary and $Q$ for the
equivariant intersection matrix of the attaching $3$-spheres.
A common lift gives a factorization $Q=P^*S$. By adding belt
spheres we can subtract any matrix of the form $P^*T-T^*P$.
Taking $T=S$ gives $2Q$ in this formula. The problem is to obtain
$Q$ itself over the integral group ring. Lift a left inverse of
$\bar P$ to an integral matrix $L$ and put $C=LP$. We solve the
problem first for $C^*QC$. A polarization identity then corrects
the difference using the integral matrix $(I-C)/2$.
The Whitney trick removes the intersections. For $3$-spheres
the identity-labelled self-intersections require a separate parity
argument, and the final framing uses $\pi_2 SO(3)=0$.

\paragraph{Closing in the same dimension.}
The reflection argument of Okun and Schreve
\cite[Theorem~4.5 and Lemma~4.6]{OS} detects a counterexample on the
closed manifold or on an intersection of its walls. In
Section~\ref{sec:close} we choose a barycentric subdivision and apply
the results of Avramidi, Okun and Schreve \cite{AOSedge} to the
individual factors of each link. All proper wall intersections,
including single walls, have vanishing fourth $\LL$-Betti number.
Thus the closed seven-dimensional manifold itself works.

\subsection{Related work}

Avramidi \cite[Theorem~23 and Corollary~25]{Ava} used rational
manifold models and reflection to obtain a counterexample in dimension
at most seven with rationally acyclic universal cover. Avramidi,
Okun and Schreve \cite[Theorem~F]{AOSgrowth} constructed a closed
seven-dimensional example with rationally acyclic universal cover,
positive $\bb4$ and virtually special hyperbolic fundamental group.
Their work on homology growth \cite[Theorem~4]{AOSmod} also gives,
for every odd prime $p$, closed locally $\mathrm{CAT}(0)$ manifolds
with positive mod-$p$ homology growth outside the middle.
In Theorem~\ref{thm:main} the universal cover is contractible
and the nonvanishing is over complex $\LL$. The role of the prime
two is to control the integral intersection problem.

Theorem~\ref{thm:thick} concerns existence of a smooth manifold
model. The suspension problem for thickenings asks when a given model
is a product with an interval. In the formulation of
Aouina and Klein \cite[\S1]{AK}, the connectivity hypothesis for
compressing an eight-dimensional thickening of a four-complex to
dimension seven requires simple connectivity. Klein's recent
obstruction theory for prescribed stable tangent data
\cite[Appendix]{Klein} also treats nontrivial fundamental groups.
Here the stable tangent framing is used only on the lower handles.
The splitting modulo two yields the integral correction directly on
the remaining attaching spheres.

Three recent preprints address vanishing in complementary settings.
OpenAI \cite{OAI4} treats dimension four, Alderliefste \cite{First}
treats degree one in dimensions at least three, and Choi
\cite[Theorem~1.1]{Choi} treats fundamental groups virtually embedding
in right-angled Artin groups. The group $H$ embeds throughout
our construction, including in $\pi_1M$ by Lemma~\ref{lem:lifts}.
It obstructs residual finiteness already at the level of the group
algebra. A finite quotient separating the support of $1-ba$ would
preserve $ab=1\ne ba$ in a finite-dimensional algebra, which is
impossible.
The construction concerns unrestricted aspherical manifolds.
The Euler characteristic of the seven-dimensional example is zero,
and the sign question for even-dimensional aspherical manifolds
remains separate.

\subsection{Conventions}

We use right cellular chains on regular covers, with columns and
matrices acting on the left. A left action becomes a right action by
inversion. The involution on $\Z[G]$ takes $g$ to $g^{-1}$,
and $*$ on matrices includes transpose. A bar denotes reduction
modulo two. For a regular $G$-cover $Y$ of a finite CW complex,
$\bb i(Y;G)$ is the von Neumann dimension of the kernel of the
completed boundary modulo the closure of the image of the next
boundary. We write $\bb i(G)$ for the value on a contractible
free model and $\bb i(X)$ for the value on the universal cover of $X$.

All our free chain modules in a fixed degree have finite rank
over the deck group whenever we take von Neumann dimensions.
We normalize the trace so that a single copy of $\LL(G)$ has
dimension one. Concretely the dimension of a closed invariant
subspace of $\LL(G)^s$ with orthogonal projection $p$ is
$\sum_{i=1}^s\langle p\delta_{1,i},\delta_{1,i}\rangle$, where
$\delta_{1,i}$ is the unit vector at $1$ in coordinate $i$.

We use the standard dimension, induction, K\"unneth and duality
theorems for $\LL$-homology \cite[Chapters~1 and~6]{Luck}. In
particular, a bounded equivariant operator on finite sums of copies
of $\LL(G)$ has kernel dimension plus closed-image dimension equal to
the dimension of the source. Inducing from a subgroup preserves
dimension, and restricting to a subgroup of finite index multiplies
dimension by that index. Cellular homotopy equivalences respecting
the covers give chain homotopy equivalences over the group ring.
Their chain maps and homotopies extend to the completions since the
matrices are finite with finite-support entries.
For papers linked to arXiv, we cite the numbering of the indicated versions.

\clearpage
\section{From a one-sided inverse to a matrix}\label{sec:matrix}

\begin{proposition}\label{prop:matrix}
Let $H$ admit a finite two-dimensional classifying space and suppose
$a,b\in\F[H]$ satisfy $ab=1\ne ba$. There is an overgroup $\Gamma$
with a finite two-dimensional classifying space and a square matrix
$D\in M_s(\Z[\Gamma])$ such that
\begin{equation}\label{eq:matrix}
 A\bar D=I_s\quad\text{over }\F[\Gamma],\qquad
 \dim_\Gamma\ker\bigl(D:\LL(\Gamma)^s\longrightarrow
                              \LL(\Gamma)^s\bigr)\ge1 .
\end{equation}
\end{proposition}

A direct lift of $b$ has the first property. To force the second
we will prescribe some rows of $D$ integrally before filling the
remaining rows modulo two. The freedom to do this is measured by
the two-sided ideal generated by
\[
                    c=1-ba,\qquad c^2=c\ne0,\qquad ac=cb=0.
\]
We write $(c)$ for this ideal in the group algebra over $\F$ of
whichever overgroup we are using.

\subsection{Separating a coefficient with squares}

The use of extra group elements to separate one coefficient of a
defect occurs in the projection construction of
\cite[\S2]{OAIdet}. Here we need a torsion-free overgroup and a
two-dimensional model. We use pairings of summands.

\begin{lemma}\label{lem:squares}
Let $H$ have a finite two-dimensional classifying space. For any
$0\ne c\in\F[H]$ there is an overgroup $H'$ with a finite
two-dimensional classifying space and an element $z\in H'$ of
infinite order such that $z-1\in(c)$.
\end{lemma}

\begin{proof}
Multiplying $c$ on the left by an element of $H$ gives a sum
$u=\sum_{h\in F}h$ with $1\in F$. Let $f=|F|$. On the vertex set $I$
of the complete bipartite graph $K_{f,f}$ take $f$ edge-disjoint perfect
matchings $E_h$, one for each $h\in F$. For instance, number the two
parts by $\Z/f$ and use the $f$ translations from the first part to
the second. Delete one edge $\{a_0,b_0\}$ from $E_1$.
In the rest of the proof $E_1$ denotes the shortened matching.

Adjoin to $H$ letters $x_i,y_i$ for $i\in I$ with relations
\begin{equation}\label{eq:match}
                x_i h y_i=x_j h y_j
        \qquad (h\in F,\ \{i,j\}\in E_h).
\end{equation}
The resulting group $H'$ retracts to $H$ by killing all new letters.
In $\F[H']$ each matched pair cancels, giving
\[
      \sum_{i\in I} x_i u y_i=x_{a_0}y_{a_0}+x_{b_0}y_{b_0}.
\]
Multiplication on the right by $(x_{b_0}y_{b_0})^{-1}$ shows that
\begin{equation}\label{eq:z}
        z=x_{a_0}y_{a_0}y_{b_0}^{-1}x_{b_0}^{-1}
                 \quad\text{satisfies}\quad z-1\in(c).
\end{equation}

We now check that the relations leave this word of infinite order.
Take the finite complex obtained from $BH$ by adding the indicated
loops and relation disks, using a fixed based loop in $BH$ for each
$h$. In the cover defined by the retraction, the preimage of $BH$ is
one copy of $EH$, since the retraction restricts to the identity on
$H$. Collapse it to a point. This is a homotopy equivalence, as it
collapses a contractible CW subcomplex. The result, up to removing
constant segments of attaching maps, is a one-vertex square complex
$S$. There are oriented loops $X_{g,i},Y_{g,i}$ for $g\in H$, $i\in I$.
The square for \eqref{eq:match} starting at $g$ has boundary
\begin{equation}\label{eq:square}
           X_{g,i}\,Y_{gh,i}\,Y_{gh,j}^{-1}\,X_{g,j}^{-1}.
\end{equation}
Here we have indexed lifts by following the word from left to right,
so lifting $h$ takes the vertex indexed by $g$ to that indexed by $gh$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,scale=.94,every node/.style={font=\small}]
 \begin{scope}
 \coordinate (p) at (0,0); \coordinate (q) at (2.5,0);
 \coordinate (r) at (2.5,2); \coordinate (s) at (0,2);
 \fill[ink!6] (p) rectangle (r);
 \draw[->,thick,ink] (p)--node[below]{$X_{g,i}$} (q);
 \draw[->,thick,ink] (q)--node[right]{$Y_{gh,i}$} (r);
 \draw[->,thick,ink] (p)--node[left]{$X_{g,j}$} (s);
 \draw[->,thick,ink] (s)--node[above]{$Y_{gh,j}$} (r);
 \draw[rust,thick] (.38,0) arc(0:90:.38);
 \draw[rust,thick] (2.12,0) arc(180:90:.38);
 \draw[rust,thick] (2.12,2) arc(180:270:.38);
 \draw[rust,thick] (.38,2) arc(0:-90:.38);
 \foreach \a in {p,q,r,s} \fill (\a) circle (1.6pt);
 \end{scope}
 \begin{scope}[xshift=4.35cm]
 \foreach \y/\a/\b in {1.8/{X^+_{g,i}}/{X^+_{g,j}},
                         .27/{Y^-_{gh,i}}/{Y^-_{gh,j}}}{
 \draw[rust,thick] (0,\y)--(1.95,\y);
 \fill (0,\y) circle (1.6pt) node[above]{$\a$};
 \fill (1.95,\y) circle (1.6pt) node[above]{$\b$};}
 \foreach \y/\a/\b in {1.8/{X^-_{g,i}}/{Y^+_{gh,i}},
                         .27/{X^-_{g,j}}/{Y^+_{gh,j}}}{
 \draw[rust,thick] (3.4,\y)--(5.35,\y);
 \fill (3.4,\y) circle (1.6pt) node[above]{$\a$};
 \fill (5.35,\y) circle (1.6pt) node[above]{$\b$};}
 \end{scope}
\end{tikzpicture}
\caption{One square and its four link edges. The two edges in the
middle column recover the matched pair. Each edge on the right
recovers $h$ from $g$ and $gh$, and the matching then recovers the
partner.}\label{fig:square}
\end{figure}

Write $+$ for the direction leaving the vertex along an oriented
loop and $-$ for the reverse direction. Figure~\ref{fig:square}
displays all types of edges of the link.
\begin{itemize}
\item At fixed $g$ the edges among the $X^+_{g,i}$ form the union
of the matchings. It is simple and bipartite. The same holds among
the $Y^-_{g',i}$ for fixed $g'$, since for each $h$ there is exactly
one $g$ with $gh=g'$.
\item The remaining edges join $X^-_{g,i}$ to $Y^+_{gh,i}$. Their
endpoints determine $h$ and $i$, hence at most one edge because $E_h$
is a matching. This part is also simple and bipartite.
\end{itemize}
These three parts have disjoint vertex sets. In particular the link
has no circuits of length less than four. In the link of any finite subcomplex the same
is true, since it is a subgraph. Such a complex is nonpositively
curved by the cubical link criterion, and its universal cover is
$\mathrm{CAT}(0)$ by Cartan--Hadamard
\cite[Corollary~I.6.3 and Theorem~I.2.7]{Davis}.
We use the usual convention allowing loops as edges
\cite[\S2]{HW}. Equivalently, subdivide each square into a
$3\times3$ grid. The old links are unchanged and the new links
are four-cycles or suspensions of discrete sets. Every sphere has image in a finite subcomplex in the CW
topology. Thus $S$ is aspherical, which proves asphericity of the
original finite complex as well.

The lift of \eqref{eq:z} at $1$ is the boundary word of the omitted
square with $g=h=1$. All four of its link edges are missing. For the
two same-letter corners this follows from disjointness of the
matchings, and for the two mixed corners from the uniqueness in the
second bullet. At each turn, including the last turn back to the
first edge, the directions are distinct and at link distance at least
$\pi$, since link edges have length $\pi/2$. Every positive power
of the word is therefore a nonconstant closed local geodesic in
any finite subcomplex containing the loop. A nullhomotopy would be
contained in such a finite subcomplex and would lift the loop to a
closed local geodesic in a $\mathrm{CAT}(0)$ space, a contradiction.
\end{proof}

\subsection{A row relation over the integers}

Take Higman's group
\[
 P_0=\langle u_0,u_1,u_2,u_3\mid
         u_i u_{i+1}u_i^{-1}=u_{i+1}^2,\ i\in\Z/4\rangle .
\]
We recall the useful properties of the presentation
(cf.\ \cite[\S1]{Martin}). Each two-generator one-relation piece is
an ascending HNN extension of an infinite cyclic group, so the
generators have infinite order. Amalgamate the pieces on $(u_0,u_1)$
and $(u_1,u_2)$ over $\langle u_1\rangle$. The two outer letters
generate a free group of rank two. Indeed, no nonzero power of either
lies in the shared cyclic group, by the homomorphisms measuring
stable-letter exponent and the infinite order of the base generators.
The amalgam normal form applies. The other two pieces give another
copy of this construction with outer letters $u_2,u_0$. Joining the
two halves along the outer free group gives $P_0$.

Consequently we may form the amalgam
\[
             \Gamma=H' *_{z=u_0} P_0 .
\]
All vertex groups embed. Each of these HNN extensions and amalgams
uses a finite graph as edge space. Gluing its cylinder to the vertex
models gives a finite model of dimension at most two, since the
universal cover is a tree of contractible spaces with contractible
edge spaces. This proves the required dimension bound for $\Gamma$.

In the quotient $\F[\Gamma]/(c)$ we have $u_0=1$. Each successive
relation gives $u_{i+1}=u_{i+1}^2$, so $u_{i+1}=1$ since it is a unit.
Thus the augmentation ideal of $\F[P_0]$ lies in $(c)$.

Put $v=(u_0-1,\ldots,u_3-1)$. There is an integral matrix
$B\in M_4(\Z[P_0])$ with
\begin{equation}\label{eq:fox}
                     vB=0,\qquad \aug B=-I_4.
\end{equation}
For the column indexed by $j=i+1$ expand
$u_i u_j u_i^{-1}u_j^{-2}-1$ by
\[
    xy-1=(x-1)y+(y-1),\qquad x^{-1}-1=-(x-1)x^{-1}.
\]
Use the coefficients on the right of the entries of $v$. Their
augmentations are the exponent sums in the relator, proving
\eqref{eq:fox}. In particular all entries of $I_4-\bar B$ lie in $(c)$.

\subsection{Completing the matrix}

\begin{proof}[Proof of Proposition~\ref{prop:matrix}]
Write $I_4-\bar B=U C_t V$, where $C_t=cI_t$ and $U,V$ have sizes
$4\times t$ and $t\times4$ over $\F[\Gamma]$. One may use a separate
index for each summand $xcy$ in each entry. Take $s=t+4$. Choose an
integral lift $D$ of the matrix on the right in the product
\begin{equation}\label{eq:completed}
 \underbrace{\begin{pmatrix}aI_t&0\\ U C_t&I_4\end{pmatrix}}_{A}
 \underbrace{\begin{pmatrix}bI_t&C_tV\\0&\bar B\end{pmatrix}}_{\bar D}
 =\begin{pmatrix}I_t&0\\0&U C_t V+\bar B\end{pmatrix}=I_s ,
\end{equation}
keeping its bottom four rows exactly $(0,B)$. The off-diagonal
blocks vanish by $ac=cb=0$, and $C_t^2=C_t$ gives the lower right
block. This proves the splitting.

Over the integers $(0,v)D=0$. The row $(0,v)$ has dense image on
$\LL$, since the adjoint of $u_0-1$ has zero kernel. A vector in
this kernel would be constant on infinite $\langle u_0\rangle$-orbits.
Hence $\overline{\im D}$ lies in a submodule of dimension $s-1$.
As $D$ is square, the kernel has dimension at least one.
\end{proof}

\section{A finite classifying space with two top-degree properties}
\label{sec:group}

We now make the two conclusions of Proposition~\ref{prop:matrix}
properties of a group. Fix $d\ge2$ and put $k=d+1$. The value
needed for the manifold is $d=3$.

For a regular $G$-cover $Y$ of a finite $d$-complex, the compactly
supported cellular cochains over $\F$ identify with
$\Hom_{\F[G]}(C_*(Y;\F),\F[G])$ as additive groups. The identification
takes a group-ring cochain to the coefficient of $1$ in its values.
In the other direction, a compactly supported cochain $\phi$ gives
the value $\sum_g\phi(e\cdot g^{-1})g$ on a lifted cell $e$.
Consequently, if $P$ is the integral top boundary, then
\begin{equation}\label{eq:dual}
 H_c^d(Y;\F)=0\quad\Longleftrightarrow\quad
              \bar P\text{ has a left inverse over }\F[G].
\end{equation}
Indeed, surjectivity of the dual boundary lets us lift each coordinate
row and stack the lifts. This description also shows invariance under
chain homotopy equivalence over the group ring, with cohomology taken
in the specified degree.

\subsection{Writing the matrix on a cover}\label{sec:cover}

Take $\Gamma,D,s$ from Proposition~\ref{prop:matrix}, using the input
theorem in the introduction. Start from a finite bouquet of circles
$T$ with an epimorphism $\pi_1T\to\Gamma$. Wedge on $s$ copies of
$S^{d-1}$ and attach $s$ cells of dimension $d$. We arrange for the
projection to $T$ that collapses the spheres to extend over the cells.
The associated $\Gamma$-cover will have top boundary $D$ in the rows
of the spheres, with zero entries in any remaining rows.

Here are explicit attaching maps. Choose lifts of the spheres at
a fixed vertex of the cover. For a summand $\pm g$ of the entry
$D_{ij}$, follow a path in the lifted graph from that vertex to its
right translate by $g$, take the $i$th sphere there with the indicated
sign and return along the path. For $d\ge3$ this is change of basepoint
on $\pi_{d-1}$. Add the resulting classes for column $j$ and project
downstairs. For $d=2$ concatenate the corresponding conjugated loops
in any fixed order. The graph paths in each lifted loop cancel as
cellular chains. In both cases the projection of the attaching map
to $T$ is nullhomotopic and the lift has precisely the required
cellular coefficients. The projection therefore extends, and still
induces an epimorphism onto $\Gamma$ after composition with the
chosen epimorphism from $\pi_1T$.

Replace this complex up to homotopy by a finite flag simplicial
complex $L$ of dimension $d$, carrying along the map to $T$.
To see how to keep the dimension fixed, triangulate the bouquet
with its extra spheres as $B$ and approximate each attaching map
by a simplicial map $p:S\to B$. Use the order complex of the
disjoint union of the posets of nonempty faces of $S$ and $B$,
adding the relation $\tau\le\sigma$ for a target face $\tau$ and a source
face $\sigma$ whenever $\tau\subseteq p(\sigma)$. This is a
simplicial model of a mapping cylinder. The order map sending
$\sigma$ to $p(\sigma)$ and fixing target faces is pointwise
below the identity, hence gives a homotopy retraction onto $\sd B$
restricting to $\sd p$ on $\sd S$. A mixed chain with first source
face $\sigma$ has at most $|\sigma|$ target faces and at most
$d-|\sigma|+1$ source faces. Thus the cylinder has dimension at most
$d$. Glue these cylinders along $\sd B$ and cone off their source
ends. Homotopy invariance of attaching along cofibrations gives the
desired model, and one more barycentric subdivision makes it flag.

Let $Y\to L$ be the connected regular $\Gamma$-cover just specified. By \eqref{eq:matrix} and \eqref{eq:dual},
\begin{equation}\label{eq:Y}
 H_c^d(Y;\F)=0,\qquad
        \beta:=\bb d(Y;\Gamma)=\dim_\Gamma\ker D\ge1 .
\end{equation}
The graph $T$ lets us use the same construction even when $d=2$.
Only regularity of the cover is needed. The complex $Y$ is flag,
since vertices of a clique project to distinct vertices of a clique
and the simplex downstairs lifts from any chosen vertex with the
specified incident edges.

Write $Y'=\sd Y$, $L'=\sd L$. Fix a finite two-dimensional $B\Gamma$
and its universal cover $E\Gamma$. The map $L'\to T$, followed by
a graph map into the $1$-skeleton of $B\Gamma$ representing the chosen
generators, lifts after cellular approximation to a $\Gamma$-map
\begin{equation}\label{eq:tip}
                   f:Y'\longrightarrow (E\Gamma)^{(1)} .
\end{equation}
In particular $f$ induces zero on cellular $d$-chains. This
point will matter when $d=2$, since $E\Gamma$ itself has $2$-cells.

\subsection{The graph product on the vertices upstairs}

For a flag complex $Y$ and integer $q\ge2$, let $W$ be the graph
product of copies of $C_q$ over its vertices. We impose the relations
in each cyclic group and commutation between groups at adjacent
vertices. The full subgraph on any set of vertices gives an embedded
graph product, by the retraction killing the other generators.
If $\sigma$ is a simplex, let $W_\sigma$ be the product of its
vertex groups, with $W_\varnothing=1$.

Let $\Sigma$ be the order complex of the poset of cosets
$w W_\sigma$ ordered by inclusion. In a chain we can choose $w$ in
its smallest member, after which the types $\sigma$ form a flag
of faces. The chamber at $w$ consists of all chains of cosets
containing $w$. It is a cone on $Y'$ with tip $\{w\}$. Write
$\Sigma_+$ for the subcomplex on the nonsingleton cosets. Thus
$\Sigma$ is obtained by attaching one such cone along its base
for each $w$.

\begin{lemma}\label{lem:coset}
For any flag complex the coset complex $\Sigma$ is contractible.
The same holds for the simplicial complex on $W$ formed by taking
a full simplex on every coset $wW_\sigma$.
\end{lemma}

\begin{proof}
For a finite complete graph the poset has a largest element and
the second complex is a simplex. This includes the empty graph.
Otherwise choose a vertex with a non-neighbor. Its deletion and
its closed star give proper full subgraphs covering all cliques,
and their intersection is its link. From the presentations, $W$
is the amalgam of the two corresponding subgroups over the link
subgroup.

For either complex take a copy of the complex for each factor on
each of its left cosets. They cover, since every simplex is carried
by a coset of a clique subgroup. Distinct copies of the same type
are disjoint. Two factor cosets of different types that meet have
intersection a coset of the link subgroup, by the normal form for
an amalgam. Their subcomplexes meet in exactly the complex on that
coset. In the order complex this follows by looking at the largest
member of a chain. In the other complex, inside an intersecting
simplex one can translate one common vertex to $1$ and intersect
the clique subgroup with the link subgroup, retaining precisely the
common generators by retraction. The incidence graph of the copies
is the Bass--Serre tree. Induction now gives a tree of contractible
complexes glued along contractible subcomplexes, hence a contractible
complex.

For arbitrary $Y$ a finite subcomplex is carried by a finite full
subgraph. Include the vertices in the finitely many types and the
letters in word representatives for the needed group elements.
The assertion follows by compactness for maps of spheres into CW
complexes and Whitehead's theorem.
\end{proof}

The deck action permutes the vertex groups using their chosen
identifications with $C_q$, giving an action of
$J=W\rtimes\Gamma$ on $\Sigma$. Define
\[
 \chi:J\longrightarrow A_q=(C_q)^{V(L)}
\]
by killing $\Gamma$ and sending each vertex group to the coordinate
of its projection to $L$. This is well defined, surjective and
injective on every $W_\sigma$. Put
\[
                     G=\ker\chi,\qquad r=[J:G]=q^{|V(L)|}.
\]

We record the stabilizers. A chain at $w$ of nonempty types
$\sigma_0\subsetneq\cdots\subsetneq\sigma_j$ has stabilizer
$wW_{\sigma_0}w^{-1}$ in $J$. Indeed the deck component must
preserve each type, and any deck transformation preserving a
nonempty simplex fixes its barycenter. The $W$-component must
preserve the smallest coset, which suffices. Thus $G$ acts freely
on $\Sigma_+$. A singleton $\{w\}$ has stabilizer $w\Gamma w^{-1}$
in both groups. There are $r$ singleton orbits under $G$, indexed
by $\chi(w)$. Indeed two singletons with equal colors are related by
left multiplication by an element of $W\cap G$. A chain containing a singleton and a larger coset
has trivial stabilizer.

\subsection{Resolving the chamber tips}

In each chamber replace the cone by the mapping cylinder of
\eqref{eq:tip}. The base $Y'\times\{0\}$ is still attached to
$\Sigma_+$ and the target at $1$ is a separate copy of $E\Gamma$.
Do this equivariantly by translating the construction at $1\in W$,
where the stabilizer is $\Gamma$. Call the result $X$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,scale=.93,every node/.style={font=\small}]
\fill[ink!6] (0,0)--(1.45,2.25)--(2.9,0)--cycle;
\draw[ink,thick] (0,0)--(1.45,2.25)--(2.9,0);
\fill[ink] (1.45,2.25) circle (2pt) node[above]{$\{w\}$};
\draw[very thick,rust] (0,0)--(2.9,0) node[midway,below]{$Y'\subset\Sigma_+$};
\draw[->,thick] (3.5,1.08)--(4.9,1.08);
\begin{scope}[xshift=5.6cm]
\fill[ink!6] (0,0) rectangle (3.2,2.25);
\fill[ink!16] (1.2,0) rectangle (2.25,2.25);
\draw[very thick,rust] (0,0)--(3.2,0) node[midway,below]{$Y'\subset\Sigma_+$};
\foreach \x in {0,1.2,2.25,3.2} \draw[ink,thick] (\x,0)--(\x,2.25);
\draw[very thick,ink] (-.35,2.25)--(3.55,2.25) node[midway,above]{$E\Gamma$};
\node at (1.72,1.12) {$\tau\!\times\! I$};
\draw[->] (4.2,1.35)node[right,align=left]{vertical\\faces}--(2.27,1);
\draw[->] (4.2,.35)node[right,align=left]{shared\\base}--(2.75,.03);
\end{scope}
\end{tikzpicture}
\caption{Replacing a chamber tip. For a top simplex $\tau$ the
end at $1$ maps into a graph. Only the base contributes a horizontal
$d$-chain. The vertical faces belong to this chamber alone.}
\label{fig:cylinder}
\end{figure}

Collapsing the contractible target spaces gives a homotopy
equivalence $X\to\Sigma$. Indeed both are double mapping cylinders
with middle space $\coprod_{w\in W}Y'$ and one end $\Sigma_+$.
At the other end the map $\coprod_{w\in W}E\Gamma\to W$ is a
homotopy equivalence, so homotopy invariance of the homotopy pushout
applies. In particular $X$ is contractible.

The $G$-action on $X$ is free, including on each new end since its
stabilizer acts by the deck action there. There are finitely many
cell orbits. Flags of nonempty types modulo $J$ correspond to flags
in $L$ by lifting, and each of the $r$ orbits of chambers contributes
the cells of $L'$ as prisms and the cells of $B\Gamma$ at its end.

We check local finiteness at the two ends of a cylinder. On
$\Sigma_+$ each vertex belongs to finitely many chambers, since
its coset is finite, and $Y'$ is locally finite. At a point of a
new end take an open neighborhood $O$ in $E\Gamma$ with compact
closure. In $X$ enlarge it by $f^{-1}(O)\times(1/2,1]$, with the
usual identification at $1$. Choose finitely many representatives
$\tau$ of the $\Gamma$-orbits of cells in $Y'$. For each $\tau$,
only finitely many translates of the compact set $f(\overline\tau)$
meet $\overline O$, by properness of the deck action on $E\Gamma$.
Equivariance of $f$ therefore implies that the enlarged neighborhood
meets only finitely many prisms.

It follows that compact sets meet finitely many cells. At most one
element of $G$ takes any given open cell to another specified open
cell, since cell stabilizers are trivial. Thus the action is proper,
and freeness makes $X\to X/G$ a covering. We have obtained a finite
classifying space $K=X/G$ of dimension $k=d+1$.

\subsection{Counting the additional equations}

The only $(d+1)$-cells are prisms over $d$-simplices in the bases.
Their boundary on the vertical faces is a copy, up to sign, of the
top boundary of $Y'$ in each chamber. On the horizontal faces it
has only the base term by \eqref{eq:tip}. Denote these two maps by
$V$ and $U$, respectively.

The vertical part alone gives $H_c^k(X;\F)=0$. Indeed a compactly
supported top cochain uses finitely many chambers. In each one,
\eqref{eq:Y} supplies a compactly supported primitive on the
vertical $d$-faces. Extend these primitives by zero to all remaining
$d$-cells. By \eqref{eq:dual} the last free module in the cellular
resolution over $\F[G]$ splits off with its image. The complementary
summand in degree $k-1$ is projective, so $\cd_{\F}G\le k-1$.

On square-summable chains each orbit of chambers gives the induction
of the top differential from the corresponding conjugate of $\Gamma$.
It follows that
\[
                        \dim_G\ker V=r\beta .
\]
Let $t_d$ be the number of $d$-simplices of $L'$. A $d$-simplex
in $\Sigma_+$ has a flag of $d+1$ nonempty types, starting with a
single vertex of $Y$. Thus its $J$-stabilizer has order exactly $q$.
Its $J$-orbit splits into $r/q$ free $G$-orbits, since the image of
the stabilizer in $J/G$ still has order $q$. There are $t_d$ such
$J$-orbits. The target $C_d^{(2)}(\Sigma_+)$ of $U$ has dimension
$t_dr/q$. Restricting $U$ to $\ker V$ therefore gives
\begin{equation}\label{eq:count}
   r\left(\beta-\frac{t_d}{q}\right)
       \le \dim_G\ker(U|_{\ker V})=\bb k(G)\le r\beta .
\end{equation}
Thus the chamber count of \cite[Theorem~5.1]{AOSgrowth} extends
to an infinite deck group, with $\bb k(G)/r$ converging to
$\bb d(Y;\Gamma)$. Since $\beta\ge1$ and $t_d$ is fixed, taking
$q>2t_d$ with $r=q^{|V(L)|}>2C$ proves Theorem~\ref{thm:group}.
Also $H\le\Gamma\le G$ by the stabilizer calculation.

\section{Saving one dimension in a thickening}\label{sec:thicken}

We prove Theorem~\ref{thm:thick}. The geometric issue is to lift
the attaching maps of the top cells to disjoint framed spheres
in the boundary of the lower handlebody. There are many possible
lifts. We first choose them coherently to control their intersection
matrix, then vary them individually to make the matrix zero.

Let $G=\pi_1K$, $R=\Z[G]$, $\epsilon=(-1)^d$ and $K_0=K^{(d)}$.
Choose lifts and orientations of the cells and write
$P:R^m\to R^l$ for the top cellular boundary. Thus $m$ counts
the top cells and $l$ the $d$-cells. By \eqref{eq:dual}, $\bar P$
has a left inverse. We compute intersections over $R$.

\subsection{A common lift and the belt spheres}

Build a stably parallelizable smooth $(2d+1)$-dimensional handlebody
$W_0$ with one handle for each cell of $K_0$, in the same index.
We give the details that identify the handle generators.
Suppose that handles through index $j-1$ have been attached, for
$j\le d$. Relative to its boundary the current manifold has handles
of index at least $2d+1-(j-1)$, by turning the handles upside down.
The attaching maps of the $j$-cells can therefore be homotoped into
that boundary. In the boundary of dimension $2d$, general position
gives disjoint embedded $(j-1)$-spheres since $2(j-1)<2d$.
Their normal bundles have rank $2d+1-j$ and are stably trivial
by the stable trivializations of the tangent bundles of the boundary
and the spheres. The rank is at least $j+1$, so the bundles are
trivial. Moreover
\[
                 \pi_{j-1}SO(2d+1-j)\longrightarrow\pi_{j-1}SO
\]
is surjective, by the sphere fibrations of the orthogonal groups.
The obstruction to extending a stable tangent framing over a handle
is the change of stable frame on its attaching sphere. Twisting the
normal framing by a preimage of the inverse change kills this
obstruction. We start with oriented balls and use compatible
orientations on the $1$-handles.

Replacing an attaching map by a homotopic one extends the previous
homotopy equivalence over the new cells using the homotopy on collars.
A handle relative to its attaching region is homotopy equivalent to
its core relative to the core boundary. Thus the equivalence
$h:K_0\to W_0$ obtained in this way respects the filtrations by
index and takes the chosen relative cell generators to the
corresponding oriented handle cores. We use these identifications
also on the universal covers.

Let $Z=\partial W_0$ and let $\iota:Z\to W_0$ be inclusion.
The relative handles now have index at least $d+1$, so $\iota$ is
$d$-connected. In particular $Z$ is connected and $\pi_1 Z=G$.
Since $\dim K_0=d$, there is a map
\begin{equation}\label{eq:section}
                    s:K_0\longrightarrow Z,\qquad \iota s\simeq h .
\end{equation}
For example, deform $h$ into the relative $d$-skeleton using the
relative CW model given by the dual handles. We use this \emph{one}
map for all the top cells. Compose it with the attaching maps of
the $(d+1)$-cells, obtaining classes
$\alpha_1,\ldots,\alpha_m\in\pi_d Z$. Paths to the basepoint specify
their lifts compatibly with the chosen lifts of the cells.
In $C_d(\widetilde K_0)$ the homology classes of the lifted attaching
spheres are represented by the columns of $P$, by the cellular
definition of the boundary. Since $K_0$ has dimension $d$, there is
no ambiguity from $(d+1)$-boundaries here.

Write $\eta_1,\ldots,\eta_l$ for the belt spheres of the index-$d$
handles. In the handle $D^d\times D^{d+1}$ the belt is
$\{0\}\times S^d$ and bounds the cocore $\{0\}\times D^{d+1}$.
In particular each $\eta_i$ vanishes in $\pi_d W_0$. These spheres
will be used to vary the $\alpha_j$ without changing their images
in $W_0$.

\subsection{The intersection calculation}\label{sec:intersection}

For compact $d$-cycles in $\widetilde Z$ use the pairing
\[
       \lambda(v,w)=\sum_{g\in G} I(v\cdot g,w)\,g ,
\]
where $I$ denotes oriented intersection. We also write $\lambda$
for the pairing on sphere classes obtained by taking homology.
The sum is finite by properness. Our convention gives
$\lambda(va,wb)=a^*\lambda(v,w)b$ for $a,b\in R$ and
$\lambda(w,v)=\epsilon\lambda(v,w)^*$. Lists of classes are
written as rows, and the $(i,j)$ entry of a pairing of lists
pairs the $i$th class in the first with the $j$th in the second.

\begin{lemma}\label{lem:pairing}
With suitable orientations of the belt spheres,
\begin{equation}\label{eq:pairing}
 \lambda(\eta,\eta)=0,\qquad \lambda(\eta,\alpha)=P,\qquad
             Q:=\lambda(\alpha,\alpha)=P^*S
\end{equation}
for some $S\in M_{l,m}(R)$.
\end{lemma}

\begin{proof}
The belts are disjoint, with product normal framings, giving the
first equality. For the second, let $W_{<d}$ denote the handlebody
before the $d$-handles are attached. In
$H_d(\widetilde W_0,\widetilde W_{<d})$ the coefficient of a
particular lifted core is intersection with its cocore. This follows
by excision in the handle, where the two disks meet once. The cocore
is disjoint from $W_{<d}$ and its boundary is on $Z$. On a cycle in
$\widetilde Z$ we can compute this intersection by pushing the cycle
slightly into a collar. There the cocore is the product of the belt
and a collar interval, so the count is exactly intersection with
the belt, with one common orientation convention. Orient each belt
to give the core coefficient. For the $g$-translate of the $i$th
cocore and the $j$th sphere, \eqref{eq:section} and the identification
of relative generators give the coefficient of $g$ in $P_{ij}$.

For the last equality it matters that we have a map on all of
$K_0$. Triangulate $Z$ and take the dual cell decomposition.
Lift the homotopy from $h$ to $\iota s$ in \eqref{eq:section},
starting with the chosen lift of $h$. This fixes a lift of $s$,
since the preimage of $Z$ in $\widetilde W_0$ is $\widetilde Z$.
Approximate $s$ cellularly in the primal triangulation, lifting
the approximation homotopy as well. Write $s_\#$ for the resulting
map on cellular $d$-chains and $p_i$ for the $i$th column of $P$.
Then $s_\#p_i$ represents the chosen lift of $\alpha_i$.
For the second variable choose a finite dual cellular cycle $z_j$
representing the chosen lift of each $\alpha_j$.

Primal $d$-cells meet their own duals transversely in one point
and miss every other dual $d$-cell. The signed counts summed over
translates define a sesquilinear pairing $J$ on \emph{chains}
which computes $\lambda$ on cycles. Thus, for the cellular basis
$e_1,\ldots,e_l$ of $C_d(\widetilde K_0)$, we can set
$S_{rj}=J(s_\#e_r,z_j)$ even when $e_r$ is not a cycle. Now
\[
 Q_{ij}=J(s_\#p_i,z_j)=\sum_{r=1}^l (P_{ri})^* S_{rj}.
\]
The common lift is what lets the same $l$ rows of $S$ work for
all $m$ attaching spheres.
\end{proof}

Addition of classes and the deck action make $\pi_d Z$ a right
$R$-module, using $\pi_d Z=\pi_d\widetilde Z$ with the indicated
basepoint paths. For $T\in M_{l,m}(R)$ the list $\alpha+\eta T$
still represents the correct attaching classes in $W_0$. Its matrix is
\begin{equation}\label{eq:change}
            Q+\epsilon P^*T+T^*P .
\end{equation}
In particular, writing $Q=P^*T+\epsilon T^*P$ will allow us to
use $\alpha-\epsilon\eta T$. The immediate choice $T=S$ gives
$P^*T+\epsilon T^*P=Q+\epsilon Q^*=2Q$. To remove the factor
of two we will use the mod-two splitting of the top boundary.

\subsection{Integral symmetrization}\label{sec:halve}

\begin{lemma}\label{lem:halve}
Let $R=\Z[G]$ with its usual involution, and let
$P\in M_{l,m}(R)$ have a left inverse modulo two.
Suppose $\epsilon\in\{1,-1\}$ and $Q\in M_m(R)$ satisfies
\[
      Q=P^*S,\qquad Q=B+\epsilon B^*
\]
for some $S\in M_{l,m}(R)$ and $B\in M_m(R)$. Then there exists
$T\in M_{l,m}(R)$ with
\begin{equation}\label{eq:goal}
                   Q=P^*T+\epsilon T^*P .
\end{equation}
\end{lemma}

\begin{proof}
Choose an integral lift $L\in M_{m,l}(R)$ of a left inverse of
$\bar P$, and put
\[
                      C=LP,\qquad U=\frac{I_m-C}{2}.
\]
The entries of $U$ are integral since $C$ reduces to the identity.
Since $C=LP$ and $Q=B+\epsilon B^*$, the matrix $C^*QC$ already
has the desired form.
\begin{equation}\label{eq:congruence}
  C^*QC=P^*T_0+\epsilon T_0^*P,\qquad T_0=L^*BC .
\end{equation}
For the difference we use the polarization identity
\begin{equation}\label{eq:polarization}
  Q-C^*QC=(I_m+C)^*QU+U^*Q(I_m+C).
\end{equation}
To check it, multiply the right-hand side by two and substitute
$2U=I_m-C$. The mixed terms $C^*Q$ and $QC$ cancel separately,
leaving $2(Q-C^*QC)$. The additive group of $R$ is torsion-free,
so we may cancel two.

Since $Q=\epsilon Q^*$, the second summand in
\eqref{eq:polarization} is $\epsilon$ times the adjoint of the first.
The factorization $Q=P^*S$ gives
\[
           (I_m+C)^*QU=QU+P^*L^*QU=P^*(S+L^*Q)U .
\]
Combining \eqref{eq:congruence} and \eqref{eq:polarization} proves
\eqref{eq:goal} with the integral matrix
\[
                   \boxed{T=L^*BC+(S+L^*Q)U}\,.
\]
Only $I_m-LP$ had to be divided by two.
\end{proof}

Lemma~\ref{lem:pairing} gives $Q=P^*S$. To write
$Q=B+\epsilon B^*$, first recall that $Q=\epsilon Q^*$.
In the skew case $\epsilon=-1$, each diagonal
entry has zero identity coefficient. In the symmetric case it has
even identity coefficient. Indeed this coefficient is the ordinary
self-intersection of a lift of an attaching sphere. For a generic
immersion it is the Euler number of the normal bundle plus twice
the signed count of double points of that lift, by intersecting
with a small push-off. The normal bundle is stably trivial, since
$Z$ is stably parallelizable and so is $S^d$. Its top
Stiefel--Whitney class vanishes, hence its Euler number is even.

These facts give $Q=B+\epsilon B^*$ over $R$. Use the strict upper
triangle of $Q$ in $B$ and zero below. On each diagonal, retain one
coefficient from each pair $g,g^{-1}$ with $g\ne1$. These are distinct
since $G$ has no involutions. At $1$ take half the coefficient in
the symmetric case and zero in the skew case. This verifies the
remaining hypothesis of Lemma~\ref{lem:halve}. Apply it and set
\begin{equation}\label{eq:corrected}
       \gamma=\alpha-\epsilon\eta T,\qquad
       \lambda(\gamma,\gamma)=Q-P^*T-\epsilon T^*P=0 .
\end{equation}
In dimension seven this is $\gamma=\alpha+\eta T$.

\subsection{From zero pairings to framed embeddings}\label{sec:whitney}

It remains to turn \eqref{eq:corrected} into disjoint attaching
regions. We give the cancellation argument, since in the skew case
the diagonal of the pairing loses all information about double
points of label $1$. We are free to change the regular homotopy
classes of the immersions and to choose the framings at the end.

Represent $\gamma$ by self-transverse immersed $d$-spheres in $Z$,
mutually transverse and with only double points. General position
gives these properties since $d\ge3$. Choose the lifts specified
by the classes. At an intersection order the two local sheets and
give the point the label $g$ if the first lifted sheet translated
by $g$ meets the second lifted sheet. Its sign uses that order of
the two oriented tangent spaces. Interchanging the sheets replaces
$(g,\delta)$ by $(g^{-1},\epsilon\delta)$.

\paragraph{Pairing the points.}
For distinct spheres fix their order. The signed count at each
$g$ is precisely the corresponding coefficient in the off-diagonal
entry of \eqref{eq:corrected}. We can pair all such points with
opposite signs at the same label.

For a single sphere, pick one element of every inverse pair
$\{g,g^{-1}\}$ with $g\ne1$. A double point with this unordered
label has a unique ordering giving the chosen element $g$.
It contributes $\delta$ to the coefficient at $g$ in the diagonal
pairing and $\epsilon\delta$ at $g^{-1}$. Indeed the two orders
are just the two ways of intersecting a lift with a translate
at this double point. A small push-off used to compute the
pairing introduces normal Euler contributions only at $1$.
Consequently the points for the chosen $g$ again pair off with
opposite signs.

For label $1$ there are two cases.
\begin{itemize}
\item When $d=3$, switching sheets reverses the sign and keeps
the label. We only need an even number of these points. If their
number is odd, introduce one more in a small ball. Then pair them
arbitrarily and order the sheets to make the signs opposite.
\item For even $d$ the sign is independent of the ordering.
Add local double points of the required sign until the signed
count at $1$ is zero.
\end{itemize}
The local operation is connected sum on a regular patch with the
Whitney immersion
\[
 S^d=\{(t,x)\in\R\times\R^d:t^2+|x|^2=1\}
       \longrightarrow\R^d\times\R^d,\qquad
                         (t,x)\longmapsto(x,tx).
\]
Only the poles have the same image, with complementary tangent
planes. Reflection in one ambient coordinate permits either sign
for even $d$. The modification is supported in a ball meeting only
the chosen patch, hence adds only a point of label $1$ and preserves
the homotopy class rel the complement of the patch.

\paragraph{Cancelling a pair.}
Join the two first preimages by an embedded arc on the appropriate
domain sphere, and likewise the two second preimages. The arcs
can avoid all other double preimages and one another, also when
both lie on one sphere. The images form a Whitney circle. It lifts
to a closed curve in $\widetilde Z$. Indeed, writing $p_i,q_i$
for the chosen lifts of the two points on sheet $i$, equality of
labels means $p_1g=p_2$ and $q_1g=q_2$. The first arc on its
$g$-translate followed by the reverse of the second arc on its
fixed lift thus closes up. This proves nullhomotopy in $Z$.

We apply the high-dimensional Whitney trick
\cite[Lemma~2.49]{RR} to the two strips along these arcs.
For a self-intersection we use the local construction in the proof
of \cite[Theorem~3.12]{RR}. The label calculation above supplies
the nullhomotopy needed for that construction in our ambient manifold.

Prescribe an inward collar of a Whitney disk along the two arcs.
At the corners use product coordinates for the transverse sheets
and take the collar there to be a quadrant in the plane of the two
arcs. The nullhomotopy fills this collar. General position rel collar
gives an embedded disk $D$ with interior disjoint from all sheets,
as $4<2d$ and $2+d<2d$. Choose a metric which is a product in the
corner charts and makes the inward direction of the disk along each
arc orthogonal to its sheet. In $\nu D$ the directions in the first
sheet perpendicular to its arc give a $(d-1)$-plane. Along the
other arc use the orthogonal complement in $\nu D$ of the analogous
plane of the second sheet. These planes agree at both corners by
the product coordinates.

Here is the orientation check. Direct both arcs from the first
point to the second. Let $t_1,t_2$ be their tangent vectors, and
orient the respective transverse frames $E_1,E_2$ along the arcs
so that $(t_i,E_i)$ orients the $i$th sheet. At either corner the
intersection sign, computed from $(t_1,E_1,t_2,E_2)$, is
\[
   (-1)^{d-1}\,
    \operatorname{sgn}_{TD}(t_1,t_2)\,
    \operatorname{sgn}_{\nu D}(E_1,E_2),
\]
where $D$ is the oriented Whitney disk with its induced normal
orientation. The first sign after $(-1)^{d-1}$ changes between
the two corners, since both arcs leave one corner and enter the
other. The intersection sign changes too, so the normal sign is
the same at both ends. This is exactly the compatibility of the
orientation of $E_1$ with the complementary orientation defined
using $E_2$ along the second arc.

The loop of planes therefore lifts to the oriented
Grassmannian of $(d-1)$-planes in $\R^{2d-2}$. This Grassmannian is
simply connected for $d\ge3$, since
\[
  \pi_1\big(SO(d-1)\times SO(d-1)\big)\longrightarrow
                  \pi_1 SO(2d-2)
\]
is onto. Extending the planes and choosing frames over the disk
gives the thickened Whitney disk. The move on the first strip
removes the pair without meeting the other sheets. This local
argument uses two disjoint strips in the domain and so applies to
self-intersections as well. Lift the homotopy starting with the
chosen lifts of the spheres. The preimages of all remaining double
points lie outside the moving strip and lift to constant paths,
so their labels and signs are unchanged. Repeating the move yields
disjoint embeddings in the desired homotopy classes.

\paragraph{Framing and attachment.}
For $d=3$ every oriented rank-three bundle over $S^3$ is trivial
because $\pi_2 SO(3)=0$. For even $d$ the normal bundles are
stably trivial and now have Euler number zero by the coefficient
at $1$ in \eqref{eq:corrected}, since there are no double points.
The kernel of stabilization
$\pi_{d-1}SO(d)\to\pi_{d-1}SO$ is generated by the clutching class
of $TS^d$. Indeed the fibration $SO(d)\to SO(d+1)\to S^d$ gives
this generator by the connecting homomorphism, and $SO(d+1)$ is
already in the stable range in degree $d-1$. The Euler number is
additive on clutching classes and is two on this generator. Hence
zero Euler number in the kernel implies triviality.

Choose normal framings and attach the $(d+1)$-handles with compatible
orientations. Each belt bounds its cocore in $W_0$, so the resulting
attaching maps in $W_0$ are homotopic to the original ones under $h$.
Replacing handles by their cores gives the homotopy type of $K$.
The manifold has nonempty boundary because a closed orientable
$(2d+1)$-manifold has nonzero top homology and $\dim K=d+1$.
This proves Theorem~\ref{thm:thick}.

\begin{corollary}\label{cor:seed}
For every $C>0$ there is a compact connected orientable aspherical
smooth $7$-manifold $N$ with nonempty boundary, of the homotopy type
of a finite $4$-complex, with $\bb4(N)>C$.
\end{corollary}
\begin{proof}
Take the classifying space from Section~\ref{sec:group} with $k=4$.
Its group is torsion-free, since a finite-dimensional free resolution
over $\Z[G]$ restricts to one over any subgroup, and a nontrivial
finite cyclic group has infinite integral cohomological dimension.
The vanishing of compactly supported cohomology proved there lets
us apply Theorem~\ref{thm:thick} with $d=3$. The homotopy equivalence
preserves asphericity and the $\LL$-Betti numbers.
\end{proof}

\section{Closing the manifold in dimension seven}\label{sec:close}

Let $N$ be the manifold of Corollary~\ref{cor:seed}. We apply the
Davis reflection group trick \cite[Chapter~11]{Davis} in the form
used by Okun and Schreve
\cite[\S4]{OS} and Avramidi \cite[\S\S4--5]{Ava}. We will prove that
for the closed manifold $M$ constructed below,
\begin{equation}\label{eq:close}
            \bb4(M)\ge 2^{|V(B)|}\bb4(N),\qquad
            \bb i(M)=0\quad(i\ge5),
\end{equation}
where $B$ is a particular flag triangulation of $\partial N$.
The point of the choice of $B$ is to control all wall intersections
before any cuts are made.

\subsection{Chambers and walls}

Take a finite PL triangulation $T$ of $\partial N$ and put
$B=\sd T$. For $v\in V(B)$ let $D_v$ be its closed dual block in
$B$, a subcomplex of $\sd B$. A nonempty set $I$ of vertices has
nonempty intersection $D_I=\bigcap_{v\in I}D_v$ precisely when
it spans a simplex of $B$. In that case $D_I$ is the order complex
of the faces containing $I$. It is a cone on $\sd\lk_B I$, a PL
ball of dimension $7-|I|$. Its boundary is covered by the
$D_{I\cup\{v\}}$ for vertices $v$ of the link.

Use a separate color for each vertex of $B$, and put
\[
 A=(C_2)^{V(B)},\qquad
 M=(A\times N)/{\sim},\qquad (a,x)\sim(a+e_v,x)\quad(x\in D_v).
\]
Here $\sim$ is generated by the indicated identifications. The
image of $A\times D_v$ is the wall $F_v$. Write
$F_I=\bigcap_{v\in I}F_v$ and $F_\varnothing=M$.
The projection to $N$ shows that $F_I$ is the image of
$A\times D_I$ for $I\ne\varnothing$.

At an interior point of $D_I$ with $s=|I|$, the chamber is locally
$\R^{7-s}\times [0,\infty)^s$ and the $D_v$, $v\in I$, are its
facets. Indeed the normal link of $D_I$ in the boundary is the
subdivision of the boundary of the simplex on $I$, coming from
the proper nonempty subfaces of $I$. For $s\ge2$, taking complements
$J\mapsto I\setminus J$ reverses this face poset. It identifies the
sector of chains of faces containing $v$ with the subdivided facet
opposite $v$. Coning gives $\partial[0,\infty)^s$ with the sector
for $v$ in the coordinate hyperplane $x_v=0$. A collar now gives
the orthant itself by the PL homeomorphism
\[
 \partial[0,\infty)^s\times[0,\infty)\longrightarrow[0,\infty)^s,
 \qquad (y,t)\longmapsto y+t(1,\ldots,1)
\]
whose inverse uses $t=\min_i x_i$. For $s=1$ the chamber chart
is just a half-space. The $2^s$ choices of incident colors fill the
orthants of $\R^s$. Hence $M$ is a closed PL manifold, the walls
are locally coordinate hyperplanes, and each nonempty $F_I$ is
a closed manifold of dimension $7-|I|$. Each wall has two sides
distinguished by its color coordinate off that wall. The chambers
are connected through the generating colors, and reversing the
orientation of $N$ in the chambers of odd color sum orients $M$.

\subsection{Which covers occur in the cutting argument?}
\label{sec:lifts}

Lift the boundary triangulation $B$ and its blocks to the preimage
of $\partial N$ in $\widetilde N$. The lifted complex $\widehat B$
is flag by simplex lifting, even if the preimage has several
components. Let $W$ be the right-angled Coxeter group on $\widehat B$,
that is, the graph product of groups of order two. For a lifted
block $\widehat D_v$ write $s_v$ for its generator. Set
\[
  \mathcal U=(W\times\widetilde N)/{\sim},\qquad
          (w,x)\sim(ws_v,x)\quad(x\in\widehat D_v).
\]
The projection to $M$ uses the covering on each chamber and the
homomorphism $W\to A$ given by the colors. It is a covering map.
For an evenly covered small chamber chart as above, the incident
generators at each lift commute and map bijectively as a group
onto the color subgroup of that chart. The copies of the chart
are therefore assembled in disjoint sets of $2^s$ orthants, each
mapping homeomorphically to the full chart downstairs.

\begin{lemma}\label{lem:lifts}
The space $\mathcal U$ is contractible. For $I\ne\varnothing$ each
component of the inverse image of $F_I$ is contractible.
The chambers and all components of the wall intersections in $M$
are aspherical and $\pi_1$-injective.
\end{lemma}

\begin{proof}
Cover $\mathcal U$ by its chambers, each a copy of $\widetilde N$.
A point $x$ of the latter belongs to a set $I(x)$ of blocks
indexed by a clique, possibly empty. The gluing at $x$ has the
particularly simple description
\[
          [w,x]=[w',x]\quad\Longleftrightarrow\quad
                            w^{-1}w'\in W_{I(x)} .
\]
Indeed, a chain of identifications keeps $x$ fixed and multiplies
the chamber label by generators from $I(x)$ only.
Thus distinct chambers indexed by $w_0,\ldots,w_j$ intersect if and
only if their labels lie in a coset of a clique subgroup. For such a
collection the intersection is exactly the lifted dual block on the
union of the supports of $w_0^{-1}w_i$ in the clique. Indeed, within
a clique subgroup an element has unique binary coordinates, and
membership in another clique subgroup requires every nonzero
coordinate to belong to it, by retraction. The union spans a face by
flagness, and the block is a ball. The nerve here has one vertex
for each chamber, hence for each $w\in W$. It is the second
complex of Lemma~\ref{lem:coset}. The nerve lemma for a locally
finite cover by subcomplexes with contractible finite intersections
now proves contractibility of $\mathcal U$.

Let $I\ne\varnothing$ span a face. In one lifted chamber choose
a lift $\widehat I$ of this face. The corresponding block is a copy
of $D_I$. Crossing a mirror in $\widehat I$ fixes that whole block
pointwise in the gluing. Any further crossing along the block is
through a vertex of $\lk_{\widehat B}\widehat I$. The lifted link
maps isomorphically to $\lk_B I$ by lifting the star of the simplex.
The subgroup on the closed star is the direct product of the
subgroup on $\widehat I$ and the subgroup on its link, by the
presentation and the full-subgraph retraction. Thus, starting with
this block, the entire component consists of copies indexed by
the link group, with just the identifications on their corresponding
facets. Indeed in any one chamber distinct lifts of $D_I$ are
disjoint, and a point on a common facet retains the same lifted
face under the crossing. These are all the local continuations.

The resulting space is the reflection construction on the ball
$D_I$ with nerve $\lk_B I$. This link is flag. Its chamber
intersections are again balls, so the same nerve argument proves
contractibility. For the empty link the component is a point.
Finally the inverse image of a single closed chamber of $M$ consists
of copies of $\widetilde N$ mapping by the given covering, as is
also seen in the orthant charts. Since the indicated restrictions
of the universal covering have simply connected components, the
inclusions are $\pi_1$-injective, and the contractible components
give the asserted universal covers.
\end{proof}

\subsection{Vanishing on the proper intersections}\label{sec:links}

For a finite flag sphere $L$ denote by $P_L$ the closed manifold
formed by reflecting the cone on $\sd L$ in its boundary dual blocks,
with one binary coordinate per vertex of $L$. This is the usual
Davis complex modulo the kernel of the abelianization of the
right-angled Coxeter group on $L$ \cite[\S3]{AOSedge}. For
$L=\{\varnothing\}$ take $P_L$ to be a point. From the description
of $D_I$, each component of $F_I$ for nonempty $I$ is
\begin{equation}\label{eq:component}
                            P_{\lk_B I}.
\end{equation}
In fact the coordinates in $I$ are identified everywhere on $D_I$,
the link coordinates give its facet identifications, and the
remaining coordinates are constant on a component.

We use two results of Avramidi, Okun and Schreve
\cite[Theorem~1.1 and Corollary~4.18]{AOSedge}. In ordinary
$\LL$-homology they give the following statements for a sphere
of dimension $m-1$.
\begin{itemize}
\item For $L=\sd\partial\Delta^m$, $\bb j(P_L)=0$ unless $2j=m$.
\item For $L$ the barycentric subdivision of any triangulation of
$S^{m-1}$, $\bb j(P_L)=0$ for $j>\lceil m/2\rceil$.
\end{itemize}
In the second statement the formulation for Coxeter groups passes
to $P_L$ by finite index. In both statements we use the convention
above for $m=0$.

\begin{lemma}\label{lem:walls}
For every nonempty $I$ and every component $D$ of $F_I$,
$\bb j(D)=0$ for $j\ge4$.
\end{lemma}

\begin{proof}
A simplex $I$ of $B=\sd T$ is a chain
$\tau_1\subsetneq\cdots\subsetneq\tau_s$ of nonempty faces of $T$.
Set $\tau_0=\varnothing$ and $a_i=|\tau_i\setminus\tau_{i-1}|$.
Separating the intervals in which a new face may be inserted gives
\begin{equation}\label{eq:join}
    \lk_B I =
       \left(\mathop{*}_{i=1}^s\sd\partial\Delta^{a_i-1}\right)
                      *\sd(\lk_T\tau_s).
\end{equation}
Indeed the open interval between two consecutive faces is the
poset of nonempty proper subsets of their difference. The final
open interval above $\tau_s$ gives the last factor.
This decomposition matters because a join of subdivisions need not
itself have been presented as one barycentric subdivision.

The construction $P_L$ takes joins to products. One can see this by
writing the cone on $\sd L$ as the order complex of all faces,
including the empty face. For a join this poset is a product, whose
realization gives the standard triangulation of the product of the
two chambers. The two sets of facet identifications are independent.
The factors preceding the last in \eqref{eq:join} therefore contribute
only in degree $(a_i-1)/2$ each, with complete vanishing if any
$a_i-1$ is odd. The last factor has manifold dimension
$b=7-|\tau_s|$ and contributes only in degrees at most
$\lceil b/2\rceil$. In the case of all $a_i-1$ even, the K\"unneth
bound for a nonzero degree $j$ is
\[
   j\le \sum_i\frac{a_i-1}{2}+\left\lceil\frac b2\right\rceil
          =\left\lceil\frac{7-s}{2}\right\rceil\le3 .
\]
Together with \eqref{eq:component} this proves the lemma.
\end{proof}

\subsection{Cutting with the ambient deck group}

Put $\Pi=\pi_1 M$. During the cuts always use the cover pulled
back from $\mathcal U\to M$, and write $\beta_j(P)$ for the
$\Pi$-dimension of its reduced $\LL$-homology over a space $P$
mapping to $M$. If $P$ is a union of components of $F_I$, this
is the sum of their ordinary $\LL$-Betti numbers, by
Lemma~\ref{lem:lifts} and induction from the stabilizers of the
lifted components \cite[Lemma~3.1]{OS}. The same holds for disjoint
copies of the chamber.

Suppose $P'$ is obtained by cutting $P$ along the wall $F$ of
color $v$, possibly with boundary from earlier cuts. Off $F$ the
$v$-coordinate is well defined. The closures $P_0,P_1$ of its
two level sets cover $P$ and intersect in $F$. The orthant
charts give $P'=P_0\sqcup P_1$, including at earlier cuts.
We claim
\begin{equation}\label{eq:cut}
 \beta_j(P')\le \beta_j(P)+\beta_j(F),\qquad
 \beta_j(P)\le \beta_j(P')+\beta_{j-1}(F).
\end{equation}
Indeed, this decomposition pulls back to the ambient cover.
With a cell structure respecting the wall, the Mayer--Vietoris
sequence on chains is degreewise split,
\[
 0\longrightarrow C_*(\widehat F)\xrightarrow{i_0-i_1}
 C_*(\widehat{P'})\longrightarrow C_*(\widehat P)
 \longrightarrow 0 .
\]
Each cell on the wall has two copies in the cut space and each
remaining cell has one. In the associated weakly exact sequence
of reduced $\LL$-homology \cite[Lemma~3.1]{OS}, the four
successive terms for $\widehat F,\widehat{P'},\widehat P,\widehat F$
have degrees $j,j,j,j-1$. Bounding the dimension of each interior
term by the sum of its neighbors gives \eqref{eq:cut}. Throughout,
the acting group is $\Pi$, even for disconnected cut spaces.

It is important to control intersections of walls here. After
one cut, the next cutting locus is itself cut open. Its Betti
numbers can change, even when the original wall is aspherical.
For disjoint sets of colors $I,J$, write $P(I,J)$ for $F_I$ cut
along the colors in $J$. Empty spaces have zero Betti numbers.
For $v\notin I\cup J$ the cutting wall in $P(I,J)$ for the next
color $v$ is $P(I\cup\{v\},J)$. By Lemma~\ref{lem:walls} and the
first inequality in \eqref{eq:cut}, induction on $|J|$ gives
\[
             \beta_j(P(I,J))=0
                  \qquad (I\ne\varnothing,\ j\ge4).
\]
Now start with $I=\varnothing$. At every cut the fourth Betti
number can only decrease, by the first inequality of \eqref{eq:cut}.
For $j\ge5$ we have vanishing on the cutting locus in both degrees
$j$ and $j-1$, so the two inequalities give equality. Cutting all
colors leaves $|A|$ disjoint copies of $N$. We have proved the
comparison
\[
   \bb4(M)\ge |A|\bb4(N),\qquad
   \bb j(M)=|A|\bb j(N)\quad(j\ge5).
\]
This gives \eqref{eq:close} since $N$ has the homotopy type of a
$4$-complex.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply \eqref{eq:close} to $N$ from Corollary~\ref{cor:seed}.
The closed orientable manifold $M$ is aspherical by
Lemma~\ref{lem:lifts}, and $\bb4(M)\ge |A|\bb4(N)>C$.
Poincar\'e duality gives $\bb3(M)=\bb4(M)$ and the vanishing
in degrees zero through two.
\end{proof}

\clearpage
\phantomsection

\end{document}